\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Vertices}{\mathcal{V}}
\newcommand{\Edges}{\mathcal{E}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ds}{\dd s}
\newcommand{\diff}{\mathbin{\triangle}}
\DeclareMathOperator*{\argmin}{arg\,min}
\allowdisplaybreaks[1]

\title{Fourth-order quantization on convex curves with corners}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the minimum integrated squared distance from a convex
plane curve of unit length to \(n\) unrestricted points through order
\(n^{-4}\). We assume the curve consists of finitely many regular \(C^4\)
pieces. At order \(n^{-3}\) each corner contributes the minimum of an
explicit function of the number of Voronoi cells shared by its two
arms. The first change from one to two shared cells occurs at an angle
strictly between \(30.0006048^\circ\) and \(30.0006049^\circ\).
At order \(n^{-4}\) the squared curvature integral and the one-sided
curvatures at the corners enter together with an integer allocation
problem on the intervening arcs. The allocation includes all tied
corner choices. We prove convergence of the shared cells to paired
intervals on the tangent rays and exclude additional cells with
vanishing mass on one arm. The resulting construction uses a bounded
search over allocations and \(O(n)\) evaluations of an arclength
parametrization. Its distortion exceeds the optimum by \(o(n^{-4})\).
\end{abstract}



\section{Introduction}

Let \(\Gamma\) be the boundary of a compact convex body in the plane,
with perimeter one. For a finite set \(A\subset\R^2\) define
\begin{equation}\label{eq:problem}
 \mathcal D(A)=\int_\Gamma \dist(x,A)^2\ds,
 \qquad V_n=\inf_{\substack{A\subset\R^2\\ |A|=n}}\mathcal D(A).
\end{equation}
Arclength is a probability measure in this normalization. A center
may lie anywhere in the plane. In particular, a center near a corner
can serve parts of both incident arcs. Such a cell uses one center
while removing length from two arcs, and its effect on the remaining
allocation persists even when the arcs are straight.

The leading term \(1/(12n^2)\) is the cost of \(n\) equal intervals
on a unit segment. It also follows from the rectifiable-measure
asymptotics of Ayd{\i}n~\cite[Theorem~1.7 in the preprint]{Aydin}.
Local error estimates for Ahlfors--David measures are given by
Zhu~\cite{Zhu}. In the present setting we derive the geometric
localization estimates directly, including a lower bound for the
length of each cell and an upper bound for its arclength span.

Exact computations for particular curves reveal several features of
the higher-order terms. Rosenblatt and Roychowdhury~\cite{Rosenblatt}
treat the circle and the equilateral triangle. Pena et al.~\cite{Pena}
analyze the regular hexagon and a semicircular boundary on which the
diameter and the circular arc have equal mass, hence different
arclength densities. Hansen et al.~\cite{Hansen} give an exact error
for regular polygons when the number of centers is a multiple of the
number of sides with quotient at least two. They also determine the
leading coefficient for general counts. Section~\ref{sec:examples}
compares the fourth-order expansion
with the exact formulas and gives the dependence on every residue
class for a regular polygon.

The local minimization problem in Section~\ref{sec:rays} concerns
two tangent rays. Convexity
orders the cells that meet both rays, even though a Voronoi region
can cut a curve in a disconnected set. A limiting minimizer of the
local problem can have extra cells supported on just one ray. We use
the Voronoi inequalities on the original curve in
Section~\ref{sec:rigidity} to rule out those limits for cells that
were shared before passage to the limit. This step determines which
integer counts enter the fourth-order problem.
Corollary~\ref{cor:algorithm} gives a direct procedure for placing
the centers and a bound on the resulting error.

\subsection{Geometry and coefficients}

Assume that \(\Gamma\) is a Jordan curve made of finitely many
pieces, each \(C^4\) and regular up to both endpoints.
Let \(\Vertices\) consist of the corners, with interior angles
\(0<\theta_v<\pi\). An interior ball in the convex body subtends a
positive angle at each boundary point, so a zero opening is excluded.
The arcs \(e\in\Edges\) between consecutive corners have lengths
\(\ell_e>0\). Adjacent pieces with matching oriented unit tangents
belong to the same arc. We call their junction a tangential join.
If \(\Vertices\) is empty, there is one periodic arc of length one. A single
corner gives a loop with two ends at that corner.

Write \(\kappa\) for unsigned curvature on the smooth pieces and
\(\kappa_v^-,\kappa_v^+\) for its two one-sided values at a corner.
The integral of \(\kappa^2\) below is the sum of the integrals on the
pieces. For \(0<\theta<\pi\) and integers \(k\ge1\), put
\begin{equation}\label{eq:RF}
 q=\sin^2(\theta/2),\qquad
 R_k(\theta)=\frac{k}{\sqrt{1-q+4qk^2}},\qquad
 F_k(\theta)=\frac{k}{6}-\frac{R_k(\theta)}{3}.
\end{equation}
Define
\[
 f_v=\min_{k\ge1}F_k(\theta_v),\qquad
 K_v=\argmin_{k\ge1}F_k(\theta_v),\qquad F_*=\sum_{v\in\Vertices}f_v .
\]
Each \(K_v\) is nonempty and finite since \(R_k\le 1/(2\sqrt q)\).
Also \(f_v<0\) since \(R_1>1/2\).

For choices \(k_v\in K_v\), abbreviate \(R_v=R_{k_v}(\theta_v)\)
and put
\begin{equation}\label{eq:T}
 T_v(k_v)=-\frac{(\kappa_v^-+\kappa_v^+)\sin\theta_v}{24}
              R_v^4(3-k_v^{-2}).
\end{equation}
For an arc \(e=uv\) let \(r_e=R_u+R_v\), counting both ends of a
loop. Set \(r_e=0\) on the periodic arc without corners. Let
\(\mathcal A_n\) be the set of integer vectors \((k,m)\) satisfying
\begin{equation}\label{eq:constraints}
 k_v\in K_v,\qquad m_e\in\mathbb Z_{\ge0},\qquad
 \sum_{e\in\Edges}m_e=n-\sum_{v\in\Vertices} k_v .
\end{equation}
For all sufficiently large \(n\), define
\begin{align}
 \Delta_e&=n\ell_e-r_e-m_e,\nonumber\\
 Q_n(k,m)&=\sum_{e\in\Edges}\frac{\Delta_e^2}{4\ell_e}
     -\frac{1}{360}\int_\Gamma\kappa^2\ds
     +\sum_{v\in\Vertices}T_v(k_v),\label{eq:Q}\\
 B_n&=\min_{(k,m)\in\mathcal A_n}Q_n(k,m).
 \label{eq:B}
\end{align}
For fixed \(k\), rounding the available lengths to whole cell counts
is the only source of oscillation in the minimum over \(m\).

\begin{theorem}\label{thm:main}
For every fixed curve as above, \(B_n=O(1)\) and
\begin{equation}\label{eq:main}
 V_n=\frac{1}{12n^2}+\frac{F_*}{n^3}+\frac{B_n}{n^4}+o(n^{-4}).
\end{equation}
The minimum in \eqref{eq:B} includes every choice at a tie in \(K_v\).
In the absence of corners \(m_e=n\) and
\(B_n=-\int_\Gamma\kappa^2\ds/360\).
\end{theorem}

All asymptotic estimates allow dependence on the fixed curve,
including its angles. To describe the geometry of the optimum,
measure arclength outwards from each corner on its two incident
arms. Fix short disjoint corner neighborhoods, each consisting of
an initial segment on each arm. A cell is \emph{shared} at \(v\)
if it takes positive length on both segments there. The other cells
are called \emph{pure}. The localization below makes this classification
independent of the chosen neighborhoods for large \(n\).

\begin{theorem}\label{thm:shape}
For all sufficiently large \(n\), every optimal quantizer has
\(k_v\in K_v\) shared cells at each \(v\). In outward arclength
multiplied by \(n\), their sets \(A_{v,i}^-,A_{v,i}^+\) can be indexed
in a common order such that, with \(h_v=R_v/k_v\),
\begin{equation}\label{eq:shape}
 \max_{1\le i\le k_v}
 \sum_{\sigma\in\{-,+\}}
 \big|A_{v,i}^\sigma\diff [(i-1)h_v,ih_v]\big|=o(1).
\end{equation}
Here \(|\cdot|\) denotes length and \(\diff\) denotes symmetric
difference. With \(m_e\) the actual pure counts, one has
\(Q_n(k,m)=B_n+o(1)\). Both conclusions are uniform over optima.
\end{theorem}

\begin{theorem}\label{thm:angle}
As the angle decreases from \(\pi\), the first transition in
\(\argmin_k F_k(\theta)\) occurs at an angle \(\theta_*\) satisfying
\[
 30.0006048^\circ<\theta_*<30.0006049^\circ .
\]
The minimizing set is \(\{1\}\) above \(\theta_*\), \(\{1,2\}\) at
\(\theta_*\), and \(\{2\}\) immediately below it.
\end{theorem}

We prove Theorem~\ref{thm:angle} in Section~\ref{sec:transition}.
The distinction between membership in \(K_v\) and minimization of
\(Q_n\) is important. At a tie, changing \(k_v\) changes both the
lengths available to the pure cells and the number of centers left
for them.

\section{Rescaling and localization}\label{sec:local}

Choose a unit-speed parametrization \(\gamma\) on \(\R/\mathbb Z\).
On each closed piece the original speed is positive and \(C^3\), so
arclength and its inverse are \(C^4\) up to the endpoints. Write
\[
 X(t)=n\gamma(t/n),\qquad t\in\R/n\mathbb Z,\qquad
 W_n=n^3V_n-\frac n{12}.
\]
In scaled coordinates we identify a cell with its parameter set.
For a measurable set \(S\) of length \(a>0\), put
\begin{align}
 c_S&=\frac1a\int_S X(t)\dd t,\nonumber\\
 D(S)&=\int_S |X(t)-c_S|^2\dd t
   =\frac1{2a}\int_S\int_S |X(t)-X(r)|^2\dd t\dd r,\label{eq:pair}\\
 E(S)&=D(S)-\frac a4+\frac16.\nonumber
\end{align}
Expanding the squares proves \eqref{eq:pair} and shows that replacing
\(c_S\) by \(b\) adds \(a|b-c_S|^2\) to \(D(S)\).
Distortion scales by \(n^3\), and the lengths of any partition into
\(n\) positive cells sum to \(n\). Using the centroids, adding centers
if necessary, and assigning each point to a nearest center gives
\begin{equation}\label{eq:trial}
 W_n\le \sum_S E(S).
\end{equation}
The affine terms in \(E\) subtract the tangent to the straight
interval cost at length one. Thus a straight interval has excess
\begin{equation}\label{eq:g}
 g(a)=\frac{a^3}{12}-\frac a4+\frac16
     =\frac{(a-1)^2(a+2)}{12}.
\end{equation}

An optimal tuple exists by continuity on a product of closed balls
containing the curve, since projection onto the ball cannot increase
the cost. Adding a center at a point of positive nearest distance
strictly decreases the error on a neighborhood. Consequently no
optimal center is redundant, and every center has a positive-length
strict region where it alone is nearest. For any measurable assignment
of ties each center equals its assigned centroid by the preceding
identity. If a pair of centers tied for nearest on a positive-length
set, assigning that set first to one and then to the other would,
by subtraction of the centroid equations, identify both centers
with its centroid. Thus ties are null. We take the strict regions
with the corners omitted as our optimal cells, and have equality in
\eqref{eq:trial}.

\begin{lemma}\label{lem:local}
There exist constants \(C,\eta>0\) such that, for all sufficiently
large \(n\), each optimal cell has scaled length at least \(\eta\)
and is contained in a circular arclength interval of length \(C\).
\end{lemma}

\begin{proof}
For circular distance \(d_c\) on \(\R/n\mathbb Z\) we have
\begin{equation}\label{eq:chord}
 c\,d_c(t,r)\le |X(t)-X(r)|\le d_c(t,r)
\end{equation}
with \(0<c\le1\) independent of \(n\). Indeed, on the original curve
compactness and injectivity give the lower estimate away from the
diagonal. Near the diagonal the chord-to-length ratio approaches
one uniformly within each arc by continuity of the tangent. Across a
corner with outgoing unit tangents \(u,w\), the chord at outward
distances \(s,t\) is \(su-tw+O((s+t)^2)\), and
\(|su-tw|\ge(s+t)\sin(\theta/2)\).

Let \(\rho\) be the maximum distance on the scaled curve to the
nearest optimal center. The centroid property and the diameter bound
give \(\rho\le n/2\). Every cell lies within circular distance
\(2\rho/c\) of any one of its points. Covering length \(n\) by
these \(n\) intervals yields \(\rho\ge c/4\). Deleting any one center
must cost at least \(\rho^3/4\) in scaled distortion. Indeed, after
deletion insert a point attaining the original maximum. Within
circular distance \(\rho/4\) of that point, the distance after
deletion is at least \(3\rho/4\) and the inserted center is at most
\(\rho/4\) away. The gain is at least
\((\rho/2)((3\rho/4)^2-(\rho/4)^2)=\rho^3/4\), which optimality
bounds by the deletion cost.

Order one representative from each cell cyclically. At most \(n/4\)
forward gaps exceed \(4\), and at most \(n/4\) cell lengths exceed
\(4\). Choose a representative with both quantities at most \(4\).
The next representative's center is within \(2\rho+4\) of its
center. Reassigning the chosen cell there gives
\[
 \rho^3/4\le 4(3\rho+4)^2 .
\]
This bounds \(\rho\) by a constant \(D_0\), so we may take
\(C=4D_0/c\).

For any cell of length \(a\), go a circular distance
\(L_0=3D_0/c\) from its representative, possible for large \(n\).
By \eqref{eq:chord} the resulting point is at least \(2D_0\) from
the cell's center. Its nearest center is different and within
\(L_0+2D_0\) of the former center. Reassignment to this competitor
gives
\[
 a(L_0+3D_0)^2\ge \rho^3/4\ge (c/4)^3/4 ,
\]
as required.
\end{proof}

For large \(n\) an interval of length \(C\) meets at most one corner.
A shared cell at that corner lies entirely within the first \(C\)
scaled units of the two arms. Every pure cell has a span of at most
\(C\) on one arc, using a local lift on a periodic arc. These facts
follow by taking the fixed neighborhoods in Section~1 sufficiently
short and using relative openness of the strict regions away from
vertices. We distinguish the two ends even on a loop. The cells
meeting an interval of bounded length lie in its \(C\)-enlargement,
so Lemma~\ref{lem:local} bounds their number independently of \(n\).

\section{Cell estimates on arcs and at corners}\label{sec:estimates}

\subsection{One-dimensional defects}

For a bounded measurable \(A\subset\R\) of length \(a>0\) and mean
\(x\), let \(I=[x-a/2,x+a/2]\). Subtracting the constant \(a^2/4\)
in the difference of the two moments yields
\begin{equation}\label{eq:defect}
 \delta(A)=\int_A(t-x)^2\dd t-\frac{a^3}{12}
 =\int_{A\diff I}\left|(t-x)^2-\frac{a^2}{4}\right|\dd t\ge0.
\end{equation}
Outside the \(\epsilon\)-neighborhoods of the endpoints of \(I\),
the integrand is at least \(\epsilon a/2\). Hence
\begin{equation}\label{eq:stable}
 |A\diff I|\le 4\epsilon+\frac{2\delta(A)}{\epsilon a}.
\end{equation}
If \(A\subset[b,\infty)\), then
\begin{equation}\label{eq:mean}
 a(x-b-a/2)=\int_{A\diff[b,b+a]}|t-b-a|\dd t\ge0.
\end{equation}
Both estimates apply to disconnected sets.

\subsection{Pure cells}

On a bounded scaled span within one smooth piece, for any original
arclength parameter \(p\) in that span after division by \(n\),
\begin{equation}\label{eq:taylor}
 |X(t)-X(r)|^2=(t-r)^2-
 \frac{\kappa(p)^2}{12n^2}(t-r)^4+O(n^{-3}).
\end{equation}
In the Taylor expansion of \(\gamma\) at \(r/n\), unit speed makes
the cubic chord coefficient vanish. The quartic coefficient is
\[
 \frac{|\gamma''|^2}{4}+\frac{\gamma'\cdot\gamma'''}{3}
 =-\frac{\kappa^2}{12}.
\]
The fourth-order position remainder contributes fifth order to the
squared chord, and \(\kappa^2\) is Lipschitz on the closed piece.
Using \eqref{eq:pair} for a pure cell with parameter set \(A\) gives
\begin{align}
 E(S)&=g(a)+\delta(A)-\frac{\kappa(p)^2}{12n^2}J(A)+O(n^{-3}),
 \label{eq:pure}\\
 J(A)&=\frac1{2a}\int_A\int_A(t-r)^4\dd t\dd r.\nonumber
\end{align}
The moment \(J(A)\) is bounded on bounded spans, and
\(J(I)=a^{-1}\int_0^a(a-y)y^4\dd y=a^5/30\).
If \(a\) stays bounded below and \(\delta(A)=o(1)\) uniformly, then
\begin{equation}\label{eq:J}
 J(A)=a^5/30+o(1)
\end{equation}
uniformly, by \eqref{eq:stable} and boundedness of the integrand on
\((A\cup I)^2\).

At a tangential join, the unit tangent is Lipschitz across the join.
For \(r<t\) the identity
\[
 (t-r)^2-|X(t)-X(r)|^2=
 \frac12\int_r^t\int_r^t |X'(\xi)-X'(\zeta)|^2\dd\xi\dd\zeta
\]
therefore bounds the difference by \(O(n^{-2})\) on bounded spans.
A pure cell whose span crosses such a join satisfies
\begin{equation}\label{eq:join}
 E(S)=g(a)+\delta(A)+O(n^{-2}).
\end{equation}
Only \(O(1)\) optimal cells have such spans by Lemma~\ref{lem:local}.

\subsection{Shared cells}

At a corner let \(u,w\) be the outgoing unit tangents,
\(N_u,N_w\) the inward unit normals, and \(\kappa_u,\kappa_w\) the
respective one-sided curvatures. The tangent at each smooth point
is a supporting line by convexity. Indeed a supporting normal exists
by separation and annihilates the tangent by differentiation.
Passing to the endpoint gives the same support property there.
The normal acceleration thus points inward whenever nonzero, and
each inward half-plane contains the other outgoing ray. In particular
\(w\cdot N_u=u\cdot N_w=\sin\theta\). Relative to the scaled vertex
the two arcs have expansions
\begin{align*}
 X_u(r)&=ru+\frac{\kappa_u r^2}{2n}N_u+O(n^{-2}),\\
 X_w(t)&=tw+\frac{\kappa_w t^2}{2n}N_w+O(n^{-2})
\end{align*}
on bounded intervals of the outward coordinates.

Let \(A,B\) be the two parameter sets of a shared cell, of lengths
\(a,b>0\). Denote by \(E^0(A,B)\) its excess with the same sets on
the tangent rays. The order \(n^{-1}\) correction to the squared
cross chord is
\(-(\sin\theta)(\kappa_u r^2t+\kappa_w rt^2)/n\).
Chords on a single arm have no term at that order. Consequently
\eqref{eq:pair} gives
\begin{align}
 E(S)&=E^0(A,B)+n^{-1}T(A,B)+O(n^{-2}),\label{eq:shared}\\
 T(A,B)&=-\frac{\sin\theta}{a+b}
 \left(\kappa_u\int_A r^2\dd r\int_B t\dd t+
       \kappa_w\int_A r\dd r\int_B t^2\dd t\right).\nonumber
\end{align}
On a bounded window with \(a+b\) bounded below, the remainder is
uniform, and \(T\) is bounded and continuous under convergence in
symmetric difference on both arms.

\section{Minimization on two tangent rays}\label{sec:rays}

\begin{lemma}\label{lem:order}
Shared cells at a corner admit a common outward order on its two
arms. On either arm every strict point of an earlier cell precedes
every strict point of a later cell.
\end{lemma}

\begin{proof}
Two strict cells lie on opposite open sides of the perpendicular
bisector of their centers. Four cyclically alternating points from
the two cells would force four distinct boundary intersections with
that line. A line with body points on both open sides crosses the
interior, since one can join two interior points on opposite sides.
Only the two ends of its intersection segment lie on the boundary,
as the open segment from an interior point to either end is interior.
Thus alternation is impossible. Choosing one point of each cell on
each arm, opposite outward orders would alternate around the curve.
Fixing the choices on one arm forces the order for all choices on
the other. Reversing the roles of the arms proves the assertion,
with transitivity inherited from the linear order on either arm.
\end{proof}

We now use only the order of the sets and their nonnegative
coordinates. In particular there may be gaps between the sets, and
the lengths on the two arms may differ.

\begin{lemma}\label{lem:rays}
Let \((A_i,B_i)\) be a finite family of bounded measurable sets of
positive length on two rays of angle \(\theta\), ordered as in
Lemma~\ref{lem:order}. Then
\begin{equation}\label{eq:raybound}
 \sum_i E^0(A_i,B_i)\ge f,\qquad f=\min_{j\ge1}F_j(\theta).
\end{equation}
For a sequence of such families of fixed size, suppose that the
sets stay in a bounded window, that each total length
\(|A_i|+|B_i|\) stays bounded below by a positive constant, and
that the sum tends to \(f\). Along a subsequence there is a
\(k\in\argmin_j F_j(\theta)\) such that the first \(k\) pairs converge
in symmetric difference to \((I_i,I_i)\), where
\begin{equation}\label{eq:paired}
 I_i=[(i-1)h,ih],\qquad h=R_k(\theta)/k,\qquad 1\le i\le k .
\end{equation}
For each subsequent pair one length tends to zero and the other
set converges in symmetric difference to a unit interval contained
in \([R_k(\theta),\infty)\).
\end{lemma}

\begin{proof}
Write \(a_i,b_i\) for the arm lengths, \(x_i,y_i\) for the means,
and set
\[
 t_i=\frac{a_i+b_i}{2},\qquad d_i=\frac{a_i-b_i}{2},\qquad
 \alpha_i=1-\frac{d_i^2}{t_i^2},\qquad P_i=\sum_{j<i}t_j.
\]
Suppress the cell index. Decomposing about the two arm means gives
\begin{align*}
 E^0={}&\delta(A)+\delta(B)+\frac{a^3+b^3}{12}-\frac t2+\frac16\\
 &+\frac{ab}{a+b}\big[q(x+y)^2+(1-q)(x-y)^2\big].
\end{align*}
On each arm the set begins at least at the sum of the preceding
lengths on that arm. Hence \eqref{eq:mean} gives \(x+y\ge 2P+t\).
Introduce
\[
 H(t,P)=\frac16-\frac t2+\frac{t^3}{6}+\frac{qt}{2}(2P+t)^2.
\]
Using \((a^3+b^3)/12=t^3/6+td^2/2\) and
\(ab/(a+b)=\alpha t/2\), we obtain the identity
\begin{align}
 E^0={}&\delta(A)+\delta(B)+(1-\alpha)g(2t)+\alpha H(t,P)
      \nonumber\\
 &+\frac{\alpha t}{2}\big\{q[(x+y)^2-(2P+t)^2]
                     +(1-q)(x-y)^2\big\}.\label{eq:decomp}
\end{align}
The second line is nonnegative. Since \(0\le\alpha\le1\) and
\(g\ge0\), each term \(E^0\) is at least \(\min\{0,H(t,P)\}\).

Retain the indices with \(H(t_i,P_i)<0\). In the sum of these
negative terms replace each \(P_i\) by the sum of the preceding
retained \(t_j\). This only decreases the sum, strictly if any
discarded index precedes a retained one, since \(H(t,P)\) increases
strictly with \(P\ge0\) for \(t>0\). Relabel the retained indices
from \(1\) to \(k\) and write \(P_i\) for the new partial sums.
If the list is empty its sum is \(0>f\). Otherwise put
\(R=\sum_{i=1}^k t_i\). The identity
\[
 H(t,P)=\frac16-\frac t2+\frac{1-q}{6}t^3
               +\frac{2q}{3}\big((P+t)^3-P^3\big)
\]
telescopes to give
\begin{align}
 \sum_{i=1}^k H(t_i,P_i)
 &=\frac k6-\frac R2+\frac{1-q}{6}\sum_{i=1}^k t_i^3
                       +\frac{2q}{3}R^3 \nonumber\\
 &\ge\frac k6-\frac R2+\frac{1-q+4qk^2}{6k^2}R^3
 \ge F_k(\theta)\ge f .\label{eq:pack}
\end{align}
The first inequality is strict unless all \(t_i=R/k\). The cubic
in \(R\) has its unique minimum on \(R\ge0\) at \(R_k(\theta)\)
by differentiation. This proves \eqref{eq:raybound}. The pairs
\((I_i,I_i)\) attain \(f\) for every minimizing \(k\).

For the convergence assertion, pass to a subsequence along which
all lengths, means, and defects converge. Boundedness of the window
bounds even the means of sets whose lengths shrink. Each limiting
\(t_i\) is positive. Apply \eqref{eq:decomp} and the preceding
inequalities to the limiting numbers, retaining the strictly negative
limiting values of \(H\). Equality throughout forces their indices to
form a nonempty initial block. By \eqref{eq:pack} its size \(k\)
minimizes \(F_k\) and each \(t_i=h\) there. For \(H<0\), equality
in \(E^0\ge H\) forces \(\alpha=1\), both defects zero, and
\(x=y=P+t/2\). The estimate \eqref{eq:stable} now gives the
convergence in \eqref{eq:paired}.

For each remaining index \(P\ge R_k\) in the limit. In fact
\begin{equation}\label{eq:append}
 H(t,R_k)>0\qquad(t>0).
\end{equation}
Appending a term of length \(t\) to the minimizing list cannot
decrease the sum by \eqref{eq:pack}, which applies to every list of
positive lengths with these partial sums. Equality would require
\(h=t=R_{k+1}/(k+1)\), whereas \(R_j/j\) is strictly decreasing
in \(j\). This argument also applies if \(F_k=F_{k+1}\).
By \eqref{eq:append} equality in \(E^0\ge0\) for the remaining
indices forces \(\alpha=0\), \(g(2t)=0\), and both defects zero.
Thus one length tends to zero and the other to one.
Equation~\eqref{eq:stable} gives a limiting unit interval on the
latter arm. The order places it beyond the initial block.
\end{proof}

For the configuration \eqref{eq:paired}, let \(R=kh\) and
\(z_i=(i-1/2)h\). The moments in \eqref{eq:shared} give
\begin{align}
 \sum_{i=1}^k T(I_i,I_i)
 &=-\frac{(\kappa_u+\kappa_w)\sin\theta}{2}
        \sum_{i=1}^k h z_i(z_i^2+h^2/12)\nonumber\\
 &=-\frac{(\kappa_u+\kappa_w)\sin\theta}{24}R^4(3-k^{-2})
 =T_v(k).\label{eq:Tsum}
\end{align}
Indeed, \(\sum_i h z_i=R^2/2\) and integration of the cube over
the intervals gives
\(R^4/4=\sum_i h(z_i^3+z_i h^2/4)\).

\section{Allocation and construction of a quantizer}\label{sec:construction}

\subsection{A bounded search}

For fixed \(k\), let
\[
 b_e=n\ell_e-r_e,\qquad
 d=\sum_v(k_v-2R_v),\qquad \mu_e=b_e-d\ell_e .
\]
Then \(\sum_e\mu_e=n-\sum_v k_v\). For all counts satisfying
\eqref{eq:constraints}, completing the square gives
\begin{equation}\label{eq:round}
 \sum_e\frac{(b_e-m_e)^2}{4\ell_e}
 =\frac{d^2}{4}+\sum_e\frac{(\mu_e-m_e)^2}{4\ell_e}.
\end{equation}
Thus \(\mu\) solves the real allocation problem for large \(n\).
Take the floors of the \(\mu_e\) and increment as many distinct
entries as needed to restore the total. The deficit is an integer
less than \(|\Edges|\), and all entries are positive for large \(n\).
This gives a feasible vector with the last sum at most
\(M=\sum_e(4\ell_e)^{-1}\). For each \(k\) it suffices to search
the integers in the ranges
\begin{equation}\label{eq:box}
 |m_e-\mu_e|\le 2\sqrt{M\ell_e}
\end{equation}
with the prescribed sum. Every conditional minimizer lies in these
ranges. There are finitely many corner choices independent of \(n\),
and even the search for \(K_v\) can stop once
\(k/6-1/(6\sqrt q)>F_1(\theta_v)\), by \eqref{eq:RF}.
This proves boundedness of \(B_n\) and, for every minimizing tuple,
\begin{equation}\label{eq:counts}
 \Delta_e=O(1),\qquad m_e=n\ell_e+O(1)>0 .
\end{equation}
Only the allocation and endpoint terms in \eqref{eq:Q} need to be
compared in the search.

\subsection{The trial partition}

Choose a minimizing tuple. In scaled coordinates take paired intervals
\eqref{eq:paired} at every corner, with \(k=k_v\). The selected
intervals at the two ends of any arc are disjoint for large \(n\).
Divide the remaining span on each arc into \(m_e\) equal intervals
of length
\[
 a_e=\frac{n\ell_e-r_e}{m_e}=1+\frac{\Delta_e}{m_e}.
\]
On a periodic arc start at any point. Denote the resulting partition
by \(\mathcal C_n\). The corner cells contribute
\(F_*+n^{-1}\sum_v T_v(k_v)+O(n^{-2})\) by
\eqref{eq:shared}, \eqref{eq:pack}, and \eqref{eq:Tsum}. On each arc,
\begin{equation}\label{eq:upperg}
 m_e g(a_e)=\frac{\Delta_e^2}{4m_e}+\frac{\Delta_e^3}{12m_e^2}
           =\frac{\Delta_e^2}{4n\ell_e}+O(n^{-2}).
\end{equation}

We record the curvature estimate in a form that also applies to the
optimal partition. Suppose there are at most \(n\) pure cells of
bounded scaled spans, disjoint up to null sets, covering all but
\(O(1)\) scaled length. Assume their lengths are uniformly \(1+o(1)\)
and their defects are uniformly \(o(1)\). Then
\begin{equation}\label{eq:integral}
 \sum_{\mathrm{pure}} E(S)
 =\sum_{\mathrm{pure}}\big(g(a)+\delta(A)\big)
 -\frac{1}{360n}\int_\Gamma\kappa^2\ds+o(n^{-1}).
\end{equation}
Indeed, only \(O(1)\) spans can cross tangential joins, by the
length and span bounds. For these use \eqref{eq:join}. For the rest,
\eqref{eq:J} gives \(J(A)=a/30+o(1)\) uniformly. If \(p_S\) is
any original parameter in the span, the error in replacing
\(\kappa(p_S)^2a/n\) by the integral of \(\kappa^2\) on the original
set is at most \(a/n\) times the oscillation of \(\kappa^2\) on
the span. The maximum oscillation tends to zero by uniform continuity
on the finitely many closed pieces. The omitted original length is
\(O(n^{-1})\), including cells crossing joins. Summing
\eqref{eq:pure} proves \eqref{eq:integral}, since the Taylor
remainders sum to \(O(n^{-2})\). This estimate uses the actual
parameter sets even when they have gaps.

In the trial partition the pure defects vanish and \(a_e=1+O(n^{-1})\).
Combining \eqref{eq:trial}, \eqref{eq:upperg}, and \eqref{eq:integral}
gives
\begin{equation}\label{eq:upper}
 W_n\le \sum_{S\in\mathcal C_n}E(S)
      =F_*+\frac{B_n}{n}+o(n^{-1}).
\end{equation}

\subsection{Placement by quadrature}

The following construction uses the arc lengths, angles, one-sided
curvatures, and an arclength parametrization with the locations of
the piece endpoints. The integral of
\(\kappa^2\) is unnecessary for placing centers.

\begin{corollary}\label{cor:algorithm}
Given the geometric data above and exact comparisons in the allocation
problem, for every sufficiently large \(n\) one can construct a set
\(A_n\) of \(n\) centers with
\[
 0\le \mathcal D(A_n)-V_n=o(n^{-4})
\]
by checking a bounded number of allocations and using \(O(n)\)
evaluations of \(\gamma\).
\end{corollary}

\begin{proof}
Use \eqref{eq:box} and the trial partition above. Return to original
arclength and split each cell into its component intervals, cutting
also at any joins of smooth pieces. For each resulting interval of
length \(l\) and midpoint \(s_0\) use the approximate mean
\[
 \frac12\left[
 \gamma\left(s_0-\frac{l}{2\sqrt3}\right)
 +\gamma\left(s_0+\frac{l}{2\sqrt3}\right)\right].
\]
Place one center per cell at the length-weighted average of these
means. The two-point Gauss rule integrates cubics exactly, so Taylor
expansion on the closed piece bounds the mean error by \(O(l^4)\).
Since \(l=O(n^{-1})\), every center differs from the exact cell
centroid by \(O(n^{-4})\) in original coordinates. The squared-error
identity following \eqref{eq:pair} bounds the additional assigned
distortion by \(O(n^{-8})\), since the original lengths sum to one.
There are only \(O(1)\) extra intervals from shared cells and joins.
If centers coincide, complete the set to size \(n\) with distinct
points. Nearest assignment can only improve the assigned cost.
Thus \eqref{eq:upper} bounds the distortion from above by the
right-hand side of \eqref{eq:main} up to \(o(n^{-4})\).
The matching lower bound proved in Section~\ref{sec:lower} yields
the assertion.
\end{proof}

\section{Rigidity of the shared cells}\label{sec:rigidity}

For an optimal partition let \(\mathcal S_v\) index the cells
shared at \(v\), and set
\[
 G_{v,n}=\sum_{i\in\mathcal S_v}E_i^0-f_v ,
\]
where \(E_i^0\) is evaluated on the actual arm sets. By
Lemmas~\ref{lem:order} and \ref{lem:rays}, \(G_{v,n}\ge0\), including
when the family is empty. Localization bounds the number of shared
cells. From \eqref{eq:pure}, \eqref{eq:join}, and \eqref{eq:shared},
\begin{equation}\label{eq:budget}
 W_n-F_*=\sum_{\mathrm{pure}}\big(g(a)+\delta(A)\big)
             +\sum_v G_{v,n}+O(n^{-1}).
\end{equation}
All terms in the two sums are nonnegative. By \eqref{eq:upper}
their sum is \(O(n^{-1})\), so
\begin{equation}\label{eq:uniform}
 \sum_{\mathrm{pure}}(a-1)^2=O(n^{-1}),\qquad
 \sum_{\mathrm{pure}}\delta(A)=O(n^{-1}),\qquad
 G_{v,n}=O(n^{-1}),
\end{equation}
where we used \(g(a)\ge(a-1)^2/6\). In particular pure lengths
are uniformly \(1+O(n^{-1/2})\).

\begin{proposition}\label{prop:rigid}
For every sufficiently large \(n\), the actual numbers of shared
cells belong to \(K_v\), and the convergence \eqref{eq:shape} holds
uniformly over optimal partitions.
\end{proposition}

\begin{proof}
Take any sequence of optima with \(n\to\infty\). By localization,
pass to a subsequence on which the shared counts are fixed at every
corner. Apply Lemma~\ref{lem:rays} using \eqref{eq:uniform} and pass
to a common subsequence. At a given corner write \(k\) for the size
of the initial block in that lemma and \(R=R_k(\theta)\). We show
that no shared cell can follow this block.

Fix \(L>C+2\), with \(C\) from Lemma~\ref{lem:local}. List the
shared cells at this corner together with all pure cells meeting
\([0,L]\) in positive length on either arm. For large \(n\) each
listed pure cell lies within \([0,L+C]\) on one arm, and no cells
shared at another corner reach the window. The list has bounded
size. Pass to a further subsequence with fixed pure counts on
each arm and converging means of the labeled pure cells. By
\eqref{eq:uniform} and \eqref{eq:stable} each such pure cell
converges in symmetric difference to a unit interval.

On each arm the limiting sets are disjoint up to null sets and
cover \([0,L]\) almost everywhere. Indeed the finite sums of their
indicators converge in \(L^1\), and the original sums equal one
almost everywhere on \([0,L]\) and are at most one elsewhere.
The initial block fills \([0,R]\) on each arm. All other nonempty
limits are unit intervals, including the longer sides of any
remaining shared cells. Those meeting \((R,L)\) in positive length
must begin at \(R,R+1,R+2,\ldots\) until \(L\) is reached. In
increasing order, each left endpoint must equal the preceding right
endpoint to avoid either a gap or an overlap. The two arms therefore
have the same limiting subdivision up to \(L\).

Suppose an additional shared cell has its longer side on the
\(u\)-arm, interchanging the arms if necessary. Its limiting unit
interval \([z,z+1]\subset[R,C]\) occurs on the \(w\)-arm for a
distinct cell, since the first cell's mass on that arm vanishes.
With \(p=z+1/2\), the two scaled centers relative to the vertex
converge to \(pu\) and \(pw\), respectively. This follows from
the centroid identity, uniform convergence of the parametrizations
to the rays on the bounded window, and vanishing mass on any short
side of either cell.

Choose a strict point of the first cell on its short \(w\)-arm.
Its coordinate \(y_n\le C\) is at least the sum of the first \(k\)
lengths there by Lemma~\ref{lem:order}. Along a subsequence
\(y_n\to y\ge R>0\). The squared distance to its own center minus
that to the competitor tends to
\[
 |yw-pu|^2-|yw-pw|^2=2yp(1-\cos\theta)>0 .
\]
This contradicts strict nearest assignment. Hence the actual
shared count is \(k\).

There are finitely many corners, so these conclusions hold on a
common subsequence. A sequence violating membership in some \(K_v\)
or violating \eqref{eq:shape} by a fixed positive tolerance could
have no such subsequence. This proves uniformity.
\end{proof}

Each arm now loses scaled length \(R_v+o(1)\) to the shared cells.
Moreover, by \eqref{eq:shared}, continuity of \(T\), and
\eqref{eq:Tsum}, at the actual count \(k_v\) we have
\begin{equation}\label{eq:actual}
 \sum_{i\in\mathcal S_v} E(S_i)
 =f_v+G_{v,n}+\frac{T_v(k_v)}{n}+o(n^{-1}).
\end{equation}
The number of moment terms is bounded and their sum differs from
\(T_v(k_v)\) by \(o(1)\), uniformly over the finitely many possible
counts. The sign of \(G_{v,n}\) holds for the actual sets at every
\(n\). Dropping this term in a lower bound therefore requires no
rate in \eqref{eq:shape}. In particular,
\begin{equation}\label{eq:lowercorner}
 \sum_{\mathrm{shared}} E(S)
 \ge F_*+\frac1n\sum_v T_v(k_v)+o(n^{-1}).
\end{equation}

\section{The fourth-order lower bound}\label{sec:lower}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:shape}]
Let \(\mathcal P_e\) consist of the pure cells on arc \(e\), and
let \(m_e=|\mathcal P_e|\). The actual counts satisfy
\eqref{eq:constraints} by Proposition~\ref{prop:rigid}. Since the
two ends of \(e\) lose a combined length \(r_e+o(1)\), we have
\begin{align}
 s_e&=\sum_{S\in\mathcal P_e}(|S|-1)
      =n\ell_e-r_e-m_e+o(1)=\Delta_e+o(1),\label{eq:length}\\
 |s_e|&\le \sqrt{m_e}\left(\sum_{S\in\mathcal P_e}(|S|-1)^2
                      \right)^{1/2}=O(1)\nonumber
\end{align}
by \eqref{eq:uniform}. For a loop the loss includes both arms of
the same corner. Thus \(\Delta_e=O(1)\) and
\(m_e=n\ell_e+O(1)>0\) also for the actual counts.

Expand \(g(a)=(a-1)^2/4+(a-1)^3/12\). The sum of the absolute
cubic terms is \(O(n^{-3/2})\), by multiplying the bound for the
sum of squares in \eqref{eq:uniform} by the maximum length
deviation. Cauchy's inequality on each arc and \eqref{eq:length}
then give
\begin{equation}\label{eq:lowerg}
 \sum_{\mathrm{pure}}g(a)
 \ge \sum_e\frac{s_e^2}{4m_e}+o(n^{-1})
 =\frac1n\sum_e\frac{\Delta_e^2}{4\ell_e}+o(n^{-1}).
\end{equation}
The replacement of \(s_e^2\) by \(\Delta_e^2\) costs \(o(1)\)
before division by \(m_e\) because both quantities being squared
are bounded.

The pure cells satisfy the hypotheses of \eqref{eq:integral} by
localization and \eqref{eq:uniform}. Dropping their nonnegative
defects and adding \eqref{eq:lowercorner} to \eqref{eq:lowerg}
with the curvature contribution yields
\begin{align*}
 W_n&\ge F_*+\frac1n\left[
 \sum_e\frac{\Delta_e^2}{4\ell_e}
 -\frac1{360}\int_\Gamma\kappa^2\ds+\sum_v T_v(k_v)
 \right]+o(n^{-1})\\
 &=F_*+\frac{Q_n(k,m)}n+o(n^{-1}).
\end{align*}
In the absence of corners the proof uses the periodic lift of each
cell, empty shared sums, and \(s_e=\Delta_e=0\). In all cases,
admissibility and \eqref{eq:upper} imply
\[
 B_n\le Q_n(k,m)\le n(W_n-F_*)+o(1)\le B_n+o(1).
\]
This comparison applies without fixing a choice along a sequence
of ties. It proves the allocation assertion of Theorem~\ref{thm:shape}
and gives \(W_n=F_*+B_n/n+o(n^{-1})\). Substituting
\(V_n=n^{-3}(W_n+n/12)\) proves \eqref{eq:main}.
\end{proof}

\section{The first transition angle}\label{sec:transition}

\begin{proof}[Proof of Theorem~\ref{thm:angle}]
For real \(x\ge1\) extend \(R_k\) to \(R(x)=x(1-q+4qx^2)^{-1/2}\).
Then
\[
 R'(x)=(1-q)(1-q+4qx^2)^{-3/2}
\]
decreases strictly in \(x\) and in \(q\) for \(0<q<1\). Hence
\(R_{k+1}-R_k=\int_k^{k+1}R'(x)\dd x\) decreases strictly in
both \(k\) and \(q\). Since
\[
 F_{k+1}-F_k=\frac13\big(1/2-(R_{k+1}-R_k)\big),
\]
each minimizing set consists of one integer or two consecutive
integers. In particular
\[
 D(q)=R_2-R_1-\frac12
 =\frac2{\sqrt{1+15q}}-\frac1{\sqrt{1+3q}}-\frac12
\]
decreases continuously from \(1/2\) to \(-1/2\). Above its unique
zero the sole minimizer is \(1\), and at the zero precisely \(1\)
and \(2\) minimize. Immediately below the zero the sole minimizer
is \(2\), since \(R_3-R_2\) is still less than \(1/2\).
The angle increases strictly with \(q\).

For an enclosure using only rational inequalities, set
\[
 U(q)=\frac4{1+15q}-\frac1{1+3q}-\frac14,\qquad
 P(q)=U(q)^2-\frac1{1+3q}.
\]
The sign of \(D(q)\) is that of \(U(q)-1/\sqrt{1+3q}\) by
squaring the two positive quantities being compared. Thus for
\(U(q)>0\) it is the sign of \(P(q)\). At the rational points
\[
 q_-=0.0669899372,\qquad q_+=0.0669899374,
\]
direct substitution and clearing positive denominators give
\[
 U(q_\pm)>0.9,\qquad P(q_-)>10^{-9},\qquad P(q_+)<-10^{-9}.
\]
To convert this enclosure to degrees, write
\(\theta=(30+e)^\circ\), \(d=\pi e/180\). Then
\[
 q=\frac12-\frac{\sqrt3}{4}\cos d+\frac14\sin d .
\]
Use \(a_-=1.73205080756\), \(a_+=1.73205080757\) as bounds on
\(\sqrt3\), verified by squaring. For \(\pi\) use the bounds
\(3.14159<\pi<3.14160\). They follow by applying the first ten and
eleven terms of the alternating arctangent series to
\(\pi/4=\arctan(1/2)+\arctan(1/3)\), an identity from tangent
addition. Put \(d_-=3.14159e/180\), \(d_+=3.14160e/180\). For the
two positive values of \(e\) below, the alternating bounds for sine
and cosine give
\[
 \frac12-\frac{a_+}{4}+\frac{d_--d_+^3/6}{4}
 \le q\le
 \frac12-\frac{a_-}{4}(1-d_+^2/2)+\frac{d_+}{4}.
\]
At \(e=0.0006048\) the upper bound is less than
\(0.06698993708<q_-\). At \(e=0.0006049\) the lower bound exceeds
\(0.06698993747>q_+\). This proves the claimed strict enclosure.
\end{proof}

\section{Examples and consequences}\label{sec:examples}

\subsection{The circle}

For a circle of perimeter one, \(\kappa=2\pi\), so
Theorem~\ref{thm:main} gives
\[
 V_n=\frac1{12n^2}-\frac{\pi^2}{90n^4}+o(n^{-4}).
\]
Indeed the exact circle formula of Rosenblatt and
Roychowdhury~\cite[Theorem~2.2.1]{Rosenblatt}, scaled to radius
\(1/(2\pi)\), is
\[
 V_n=\frac1{4\pi^2}\left[1-
       \left(\frac{\sin(\pi/n)}{\pi/n}\right)^2\right].
\]
Its Taylor expansion gives the same curvature correction.

\subsection{Regular polygons}

Let \(\Gamma\) be a regular \(d\)-gon of perimeter one and write
\(n=dt+s\), \(0\le s<d\). Every angle is at least \(60^\circ\),
so Theorem~\ref{thm:angle} gives \(k_v=1\). Put
\[
 R=(1+3\cos^2(\pi/d))^{-1/2},\qquad b=d(2R-1).
\]
There are no curvature contributions. Since the arc targets are
equal, transferring one count from a larger to a smaller entry
strictly decreases the sum of squares whenever they differ by at
least two. The minimizing counts consist of \(s\) entries \(t\)
and \(d-s\) entries \(t-1\). Substitution into \eqref{eq:Q} gives
\begin{equation}\label{eq:polygon}
 F_*=-\frac b6,\qquad B_n=\frac{b^2+s(d-s)}4 .
\end{equation}
For \(s=0\) and \(t\ge2\), the exact probability error of
Hansen et al.~\cite[Proposition~2.3 in the preprint]{Hansen}
reduces after division by the squared perimeter
\((2d\sin(\pi/d))^2\) to
\[
 \frac{1}{12(n+b)^2}.
\]
Here one uses \(6\cos(2\pi/d)+10=4/R^2\). Its expansion agrees
with \eqref{eq:polygon} for \(s=0\). For general counts the term
\(s(d-s)/4\) measures the additional fourth-order cost of rounding.

\subsection{Two tied corners}

Take a rhombus with acute angles \(\theta_*\). Round its two obtuse
corners by congruent circular arcs tangent to the adjacent sides,
choosing the arcs sufficiently short to leave straight segments at
the acute corners. The rounding preserves convexity and central
symmetry. Rescale the boundary to perimeter one. The two arcs between
the remaining corners each have length \(1/2\), and the one-sided
curvatures at both corners vanish.

Write \(k_1,k_2\in\{1,2\}\) for the shared counts and abbreviate
\(R_j(\theta_*)\) by \(R_j\) for \(j=1,2\). Since \(R_2-R_1=1/2\),
\(k_i-2R_{k_i}=1-2R_1\) for either choice. The first term on the
right of \eqref{eq:round} is therefore constant, and the two real
counts both equal \((n-k_1-k_2)/2\). The minimum of the second
term is zero for an even residual count and \(1/4\) for an odd
one. Both parities of \(k_1+k_2\) are available. Consequently
\[
 B_n=(1-2R_1)^2-\frac1{360}\int_\Gamma\kappa^2\ds .
\]
The gap of \(1/4\) and Theorem~\ref{thm:shape} force every optimum
for sufficiently large odd \(n\) to have one shared cell at one
corner and two at the other. For sufficiently large even \(n\)
the two counts must agree. Thus a fixed local choice at both tied
corners would miss the fourth-order minimum on one parity of \(n\).

\bibliographystyle{plain}
\bibliography{refs}
\end{document}